\documentclass[11pt,twoside]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,hmargin=1.13in,top=1.1in,bottom=1.06in,
 headheight=15pt,headsep=16pt,footskip=30pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage{hyperref,bookmark}
\definecolor{ink}{HTML}{18344A}
\definecolor{accent}{HTML}{08645E}
\hypersetup{pdftitle={Testing exponential retention with an unknown floor in three visits per person},
 pdfauthor={Joshua Nunley},pdfkeywords={experimental design, retention, mixtures, goodness of fit, repeated observations},
 colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\eps}{\varepsilon}
\newcommand{\T}{\mathcal T}
\newcommand{\Coh}{\mathcal C}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\visit}{\textcolor{ink}{$\bullet$}}
\newcommand{\lastvisit}{\textcolor{accent}{$\blacksquare$}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\allowdisplaybreaks[1]
\makeatletter
\def\ps@retention{\let\@oddfoot\@empty\let\@evenfoot\@empty
 \def\@oddhead{\small\color{ink}\textsc{Testing exponential retention}\hfil\thepage}
 \def\@evenhead{\small\color{ink}\thepage\hfil\textsc{Joshua Nunley}}}
\makeatother
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Testing exponential retention with an unknown floor\\[4pt]
in three visits per person\par}
\vspace{8pt}
{\large Joshua Nunley\par}
\vspace{3pt}
{\small December 2026\par}
\end{center}
\begin{abstract}
Can a mixture of exponential rates within a person be distinguished
from variation in rates across people? We allow each person a permanent
floor and observe conditionally independent binary answers on a stable
individual curve. The available delays are $t,2t,3t$ over $L$ dyadic
scales. We test exact individual fit by one exponential above a floor
against a mean squared uniform fitting error of at least $\eps^2$.
A prescheduled test uses $O(L/\eps^2)$ people and
$O(\eps^{-2}\log(2L/\eps))$ answers at each of three visits per person.
All cohorts share an exponentially late final visit. If each scheduled
triple admits a good fit to a given curve, one fit works across the
menu with only a constant loss. Already at one scale, two menu dates
per person cannot give the same recruitment guarantee even with
unlimited repetition. Restricting each person to one local triple $(t,2t,3t)$
precludes a uniform guarantee under both bounds together.
With only two answers per person, exact pair laws identify the null,
yet testing requires $\Omega(L^2/\eps^4)$ people for small $\eps$.
\end{abstract}

\section{The design problem}\label{sec:model}

Suppose half the population retains information with success probability
$u^h$ at delay $h$ and the other half with probability $v^h$.
One response from each person gives exactly the same data law as a
population in which everyone has success probability $(u^h+v^h)/2$.
When $0<u<v<1$, the two populations give different answers to the
question of whether every individual follows a single exponential,
even allowing a permanent component. To distinguish them, a design
must retain information about which answers came from the same person.

\subsection{Individuals, observations and loss}
For an integer $L\ge 1$ define
\[
 \T=\{2^j:0\le j<L,\ j\text{ an integer}\},\qquad
 D=\bigcup_{t\in\T}\{t,2t,3t\},\qquad T=3\cdot2^{L-1}.
\]
Delays are measured from a common origin for each individual. People
are independent draws from one arbitrary population of curves with
known baseline $x(0)=1$ and success probabilities
\begin{equation}\label{eq:model}
 x(h)=a+(1-a)\int_{[0,1]}u^h\dd F(u),\qquad h>0.
\end{equation}
Both $a\in[0,1]$ and the probability measure $F$ on $[0,1]$ may vary
across people. Only the values on $D$ enter the experiment. Mass at
one in $F$ can also contribute to permanent retention.

Before receiving any answers the investigator sets the entire schedule,
possibly using random coins independent of the population draws.
It specifies the participants, delays in $D$ and answer counts at each
delay. Given the curves and schedule, all answers are independent
Bernoulli variables with the specified success probabilities. Repeats
are parallel items measuring the same unchanged probability. No earlier
test affects a later response. The investigator observes the design
and the answers, with person labels, and may process them jointly.

Write $y(h)=1-x(h)$ for the failure probability and
$\mu=a\delta_1+(1-a)F$. Then
\[
 y(h)=\int_{[0,1]}(1-u^h)\dd\mu(u).
\]
For a nonempty subset $A\subseteq D$ put
\begin{equation}\label{eq:loss}
 f_{b,v}(h)=b(1-v^h),\qquad
 \rho_A(y)=\min_{0\le b,v\le 1}\ \max_{h\in A}|y(h)-f_{b,v}(h)|,
 \qquad \rho=\rho_D .
\end{equation}
The minimum exists by compactness. The fitted success probability is
$1-b+bv^h$, with free floor parameter $1-b$. For $0<\eps\le 1/4$ the task is
\begin{equation}\label{eq:test}
 H_0:\ \rho(y)=0\ \text{almost surely}
 \qquad\text{versus}\qquad
 H_1:\ \E[\rho(y)^2]\ge\eps^2 .
\end{equation}
Thus the fit is chosen separately for each person before averaging the
squared error. Each worst-case error probability must be at most $1/3$.

\subsection{A prescheduled test and two restrictions on attendance}

A visit means one person at one positive delay. Count all answers by
that person at that delay against a single cap, even if subdivided.
All resource bounds hold on every realization of the design. Put
\[
 \Coh=\{(t,2t,T):t\in\T\}
       \ \cup\ \{(t,3t,T):t\in\T,\ 3t<T\}.
\]
The condition $3t<T$ avoids a repeated terminal date. Assign a fresh
cohort to each of the $2L-1$ triples. Each person attends all three
dates of one triple, including the common last visit at $T$. We
identify a triple with its set of dates.

\begin{theorem}[Three visits]\label{thm:main}
For every admissible individual curve,
\begin{equation}\label{eq:main}
 \rho(y)\ \le\ 10000\max_{A\in\Coh}\rho_A(y).
\end{equation}
For every $L\ge1$ and $0<\eps\le1/4$, the design above admits a test of
\eqref{eq:test} with both errors below $1/3$. It uses
\begin{equation}\label{eq:costs}
 N=O(L/\eps^2)\quad\text{people},\qquad
 R=O\bigl(\eps^{-2}\log(2L/\eps)\bigr)\quad\text{answers per visit}.
\end{equation}
This gives $3N$ visits and $3NR=O(L\eps^{-4}\log(2L/\eps))$ answers.
Given a reciprocal power of two in $(\eps/2,\eps]$, the test takes
polynomially many bit operations in $L$ and $1/\eps$.

For any fixed $C_1,C_2>0$, the following restrictions preclude a
uniform guarantee of both errors at most $1/3$.
\begin{enumerate}
\item \emph{Two menu dates.} For $L=1$ and all sufficiently small $\eps$,
every design using at most two distinct dates from $D$ per person
needs more than $C_1L/\eps^2$ people, even with arbitrary replication.
\item \emph{Local triples.} Suppose each person's dates lie in some
$\{t,2t,3t\}$ with $t\in\T$, possibly different for different people.
For $\eps=L^{-2/3}$ and all sufficiently large $L$, the bounds
$N\le C_1L/\eps^2$ and $R\le C_2\eps^{-2}\log(2L/\eps)$ cannot both be met
by a successful test.
\end{enumerate}
\end{theorem}

\begin{center}
\begin{minipage}{0.44\linewidth}
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lccccccc@{}}
\toprule
&\multicolumn{7}{c}{Delay}\\
\cmidrule(l){2-8}
Cohort & 1&2&3&4&6&8&\textcolor{accent}{12}\\
\midrule
1 &\visit&\visit&&&&&\lastvisit\\
2 &\visit&&\visit&&&&\lastvisit\\
3 &&\visit&&\visit&&&\lastvisit\\
4 &&\visit&&&\visit&&\lastvisit\\
5 &&&&\visit&&\visit&\lastvisit\\
\bottomrule
\end{tabular}
\end{minipage}\hfill
\begin{minipage}{0.52\linewidth}
\small
\textbf{The schedule for three scales.}
Each person follows one row. Circles mark the first two visits and
squares mark the last. For example, a person in cohort 3 answers
items at delays $2,4,12$. The value at 12 is compared to that same
person's earlier answers. A separate group observed only at 12
would lose this link.
\end{minipage}
\end{center}

The test fits each person's three empirical failure proportions and
rejects if any one fit has too large a residual. For a fixed curve,
restricting a menu-wide fit always gives $\max_{A\in\Coh}\rho_A\le\rho$.
The theorem proves the reverse bound up to a constant, even when the
best parameters vary across triples. This is essential because different
cohorts contain different people. Their fitted parameters may disagree
even under the null.

\subsection{Identification and the cost of limiting answers}

\begin{theorem}[Two answers]\label{thm:pair}
The exact population laws of within-person response pairs on $D$,
including equal delays, determine whether $H_0$ holds. Yet for every
$L\ge1$ and $0<\eps\le 3/10240$ there are populations in the opposing
hypotheses whose laws of two answers at the same delay agree at every
positive delay. Moreover, any prescheduled test of \eqref{eq:test}
using at most two answers per person at equal or different menu
delays and meeting both error bounds requires at least
\begin{equation}\label{eq:pairbound}
 \frac{\gamma^4}{36}\,\frac{L^2}{\eps^4}
 \quad\text{people},\qquad \gamma=\frac{3}{5120},
\end{equation}
throughout this same range of $L$ and $\eps$.
\end{theorem}

For $n$ complete pairs the charge is $2n$ answers and $n+n_{\ne}$
visits, where $n_{\ne}$ counts people assigned distinct delays.
Even if all second visits are available, a bound of order $L/\eps^4$
on recruitment fails uniformly. We do not establish a matching upper
bound for the two-answer experiment.

\subsection{Relation to earlier work}
Individual differences in rates can change the shape of an average
forgetting curve \cite{aggregation}. A nonzero asymptote can also
matter for the fit \cite{asymptote}. To distinguish power-law and
exponential models of retention, Cavagnaro, Pitt and Myung
\cite{adaptive} compared adaptive, random and roughly geometrically spaced
delays. Their geometric schedule used nine delays from one to forty
seconds in random order. They reported Bayes factors for individual
participants. Our population test fixes all delays in advance and
assumes stable curves and conditionally independent responses.
Binary observations at chosen delays also differ from durations
drawn from a mixture of exponential distributions.

At a fixed delay, replicated binary answers give estimates of moments
of individual success probabilities \cite[\S2.1, Lemma~1]{binomial}.
Vandermeulen and Scott \cite[Theorems~4--5]{grouped} study identification
of a finite mixture from groups of observations sharing one component.
Here we use products of probabilities at different delays on one
curve. We ask whether almost every curve in an arbitrary population
admits a single-rate fit.
For the classical moment results of Curto and Fialkow on finite
rank and flat extension, see Laurent and Mourrain
\cite[\S\S1.1--1.2]{moments}. Section~\ref{sec:individual} needs
only a two-by-two determinant, which we compute as a weighted variance.
Section~\ref{sec:pairs} gives two populations matching all same-delay
pair laws and a separate construction for the sample-size bound.

For a specified alternative, Dette and Titoff \cite[Theorem~2.1]{dt}
relate $T$-optimal discrimination to best uniform approximation.
For two exponential terms against one they report an upper bound
of three support points \cite[Example~4.3 and \S5.2]{dt}.
The locations in their Table~4 vary with the specified parameters.
For their likelihood-ratio simulation they assign $2\%$ of the design
mass to a fourth location.

Dette, Melas and Shpilev
\cite[Theorem~3.3]{robust} give a standardized maximin efficiency
bound for nested linear regressions.
In their report on exponential regression, Biedermann, Dette and
Pepelyshev \cite{expdesign} assume a common response curve and
independent errors of equal variance. They compare designs using
information matrices and consider standardized efficiency over a
parameter region. Here the rate enters nonlinearly and both rate
and floor can vary across people. The same family $\Coh$ must work
for every curve and allow separate fits on its triples.

Two unpublished arguments from this project for pure exponentials
on finite menus inform the proofs. One uses exact moments of squared residuals.
The other uses variance bounds for products of independent residual
estimates, propagates errors in both directions along a dyadic chain
and hides the transition scale for a sampling lower bound.
With a free floor the pure relation $x(2t)=x(t)^2$ need no longer
hold. Section~\ref{sec:propagate} uses a terminal normalization and
an exact two-point fit to control error in both directions.
Section~\ref{sec:test} turns this bound into a finite test.
Section~\ref{sec:limits} proves the two attendance obstructions.
All specialized arguments are given below.

\section{What can be fitted on two or three dates?}\label{sec:individual}

Two dates admit an exact fit to any curve in the model. A third
date can force a discrepancy. These facts will be used for different
purposes, first to study exact pair laws and later to design a test.

\begin{lemma}[Matching two dates]\label{lem:two}
If $0<h<g$ belong to $D$, then $y$ agrees with some $f_{b,v}$ at both
dates, with $b,v\in[0,1]$.
\end{lemma}
\begin{proof}
Write $Y=y(g)$. If $Y=0$, monotonicity gives $y(h)=0$ and $b=0$
works. Otherwise let $v_0=(1-Y)^{1/g}$. Concavity of $w^{h/g}$ gives
\[
 1-y(h)=\int (u^g)^{h/g}\dd\mu(u)
       \le \left(\int u^g\dd\mu(u)\right)^{h/g}=v_0^h .
\]
Thus $1-v_0^h\le y(h)\le Y$. On $[0,v_0]$ the continuous ratio
$(1-v^h)/(1-v^g)$ has endpoint values $1$ and $(1-v_0^h)/Y$,
which bracket $y(h)/Y$. Choose a matching $v$ and put
$b=Y/(1-v^g)$. Then $b\le1$ because $v\le v_0$. This includes $Y=1$,
when $v_0=0$ and both failure probabilities equal one.
\end{proof}

\begin{lemma}[Successive failure increments]\label{lem:det}
For $t\in\T$ put $y_i=y(it)$, $i=1,2,3$, and
\[
 D_t(y)=y_1(y_3-y_2)-(y_2-y_1)^2 .
\]
Then $D_t(y)\ge0$ and $D_1(y)=0$ if and only if $\rho(y)=0$.
If $0<b_0\le1$ and $y_i\le b_0$ on this triple, then
\begin{equation}\label{eq:witness}
 D_t(y)\ge 3b_0^2/512\quad\Longrightarrow\quad
 \rho(y)\ge\gamma b_0 .
\end{equation}
\end{lemma}
\begin{proof}
Take the image of $(1-u^t)\dd\mu(u)$ under $u\mapsto u^t$.
Its moments of orders $0,1,2$ are $y_1,y_2-y_1,y_3-y_2$.
Expanding the determinant gives
\begin{equation}\label{eq:variance}
 D_t(y)=\tfrac12\iint
 (1-u^t)(1-w^t)(u^t-w^t)^2\dd\mu(u)\dd\mu(w).
\end{equation}
At $t=1$ a zero determinant means that the weighted measure is zero
or, after normalization, has variance zero. Hence $\mu$ is concentrated
at one and at most one other point, which may be zero. Such a measure
gives a curve $f_{b,v}$ in failure coordinates. Conversely, any
$f_{b,v}$ has zero determinant, so agreement on the menu suffices.

For the quantitative assertion compare the triple to
$z_i=f_{b,v}(it)$ within maximum error $d\le b_0$. Then $z_i\le2b_0$.
Both triples are nondecreasing. In the first product the differences
of the factors cost at most $2b_0d+2b_0d$, by first changing the
increment and then the first factor. For the square, the sum of the
two increments is at most $3b_0$ and their difference at most $2d$.
Thus $D_t(y)\le10b_0d$. This proves \eqref{eq:witness} for all such
fits, and larger errors already exceed $\gamma b_0$.
\end{proof}

\lead{Identification from exact laws.}
The nonnegativity in Lemma~\ref{lem:det} makes the null equivalent to
$\E D_1(y)=0$. Write $p_{hg}$ for the probability of two failures on
the same person at delays $h,g$, using two distinct responses even
when $h=g$. Conditional independence gives $p_{hg}=\E[y(h)y(g)]$.
Consequently
\begin{equation}\label{eq:exact}
 \E D_1(y)=p_{13}+p_{12}-p_{22}-p_{11}.
\end{equation}
The four pair laws can refer to four different cohorts. The common
population makes them compatible in \eqref{eq:exact}. This is an
identity for population probabilities. Its right side may be very
small under a separated alternative.

\section{The two-answer experiment}\label{sec:pairs}

\subsection{Identical data from same-delay pairs}
Take $v=1/2$ and let
\[
 W=v^{2^J},\qquad \Prob(J=j)=2^{-j-1}\quad(j=0,1,\ldots),
 \qquad G(h)=\E W^h .
\]
Conditioning on $J=0$ or $J\ge1$ gives $2G(h)=v^h+G(2h)$.
For each person choose a column of the following table with probability
$1/2$ each and draw any required $W$ once. Entries are success
probabilities at positive delays.
\[
\begin{array}{lcc}
 \toprule
 &\text{First branch}&\text{Second branch}\\
 \midrule
 \text{Null population}& W^h & 1/2\\
 \text{Alternative population}&v^h/2&(1+W^{2h})/2\\
 \bottomrule
\end{array}
\]
All curves have baseline one. The constant branch is allowed with
floor $1/2$ and factor zero. The first alternative branch mixes mass
equally at zero and $v$. Its failure triple at $1,2,3$ is
$(3/4,7/8,15/16)$, with $D_1=1/32$. By \eqref{eq:witness} with
$b_0=1$, its distance is at least $\gamma$. Hence the second
population satisfies $\E\rho^2\ge\gamma^2/2$.

For a fixed positive $h$, the first two moments of $x(h)$ are
\[
\begin{array}{lcc}
 &\E[x(h)]&\E[x(h)^2]\\[2pt]
 \text{Null}&G(h)/2+1/4&G(2h)/2+1/8\\
 \text{Alternative}&(v^h+1+G(2h))/4&
             (v^{2h}+1+2G(2h)+G(4h))/8 .
\end{array}
\]
The recursion at $h$ and $2h$ makes the two rows equal. For moments
$m_1,m_2$, the probabilities of $(1,1),(1,0),(0,1),(0,0)$ at $h$
are $m_2,m_1-m_2,m_1-m_2,1-2m_1+m_2$. Thus all same-delay pairs have
identical laws in the two populations. This equality even persists
when the common delay for each fresh person is chosen using previously
observed pairs, by conditioning on that history.

For distinct positive $h,g$, expansion using the recursion at $h+g$
gives the difference in probabilities of two successes, alternative
minus null, as
\[
 \frac{G(2h)+G(2g)-2G(h+g)}8
   =\frac18\E\bigl[(W^h-W^g)^2\bigr]>0.
\]
Thus separating the two dates reveals information for this example.
A different population comparison is needed to bound the sample size
when the two dates can differ.

\subsection{Information for a prescribed schedule}\label{sec:info}
We record the testing facts used below. Write $\KL(Q\|P)$ for relative
entropy with natural logarithms, and
$\chi^2(Q\|P)=\E_P[(\dd Q/\dd P-1)^2]$ when $Q\ll P$.
The inequality $\log s\le s-1$ gives $\KL\le\chi^2$.
For independent records conditional on a common design seed, the
likelihood ratio factors. Taking the expectation of its logarithm
adds the conditional relative entropies. Including the seed averages
this sum over the same seed law in both populations. We may also
include the independent random coins of a test.

For any event with probabilities $q,p$ under $Q,P$, respectively,
Jensen's inequality on the event and its complement gives
\[
 \KL(Q\|P)\ge q\log(q/p)+(1-q)\log((1-q)/(1-p))\ge2(q-p)^2 .
\]
For the second inequality, as a function of $q$ the binary divergence
vanishes with its derivative at $p$ and has second derivative
$1/[q(1-q)]\ge4$. Endpoints follow by limits. Taking a supremum gives
Pinsker's bound $\TV(Q,P)\le\sqrt{\KL(Q\|P)/2}$. The rejection event
alone requires $\TV(Q,P)\ge1/3$ for any test meeting the error bounds
on an opposing pair of populations.

\subsection{Hiding the scale of within-person mixing}
Fix $\eps\le\gamma/2$ and put $b_0=2\eps/\gamma\le1$. For
$j=0,\ldots,L-1$ set
\[
 r_j=2^{-1/2^j},\qquad r_{-1}=1/4,\qquad r_j^2=r_{j-1}.
\]
Both populations give half their mass to the constant success
probability $1/2$ at positive delays. In the other half choose $j$
uniformly among the $L$ indices. Under the null choose one of
$r_j,r_{j-1}$ with equal probabilities once for the person and use
$x(h)=1-b_0+b_0r^h$ with that factor $r$. Under the alternative use
\[
 x(h)=1-b_0+\tfrac12 b_0(r_j^h+r_{j-1}^h).
\]
For $t=2^j$ the factors raised to $t$ are $1/2$ and $1/4$.
By \eqref{eq:variance} the mixed curve has
\[
 D_t(y)=\frac{b_0^2}{4}(1-1/2)(1-1/4)(1/2-1/4)^2
       =3b_0^2/512.
\]
Its failure probabilities are at most $b_0$, so the alternative has
$\E\rho^2\ge\gamma^2b_0^2/2=2\eps^2$.

Consider any prescribed delays $h,g$ in the menu, possibly equal.
The two populations give the same one-answer marginals.
Let $\Delta_j(h)=r_j^h-r_{j-1}^h\ge0$. For fixed $j$ the covariance
of the two success probabilities due to choosing one random factor
is $b_0^2\Delta_j(h)\Delta_j(g)/4$. Averaging in $j$ and including
the common branch, the null minus alternative difference in the
probability of two successes is therefore
\begin{equation}\label{eq:tel}
 \eta(h,g)=\frac{b_0^2}{8L}\sum_{j=0}^{L-1}\Delta_j(h)\Delta_j(g)
 \le\frac{b_0^2}{8L}.
\end{equation}
Indeed $\sum_j\Delta_j(h)=r_{L-1}^h-r_{-1}^h\le1$ and
$\Delta_j(g)\le1$. A pair spanning many scales obeys the same bound.

The matched marginals imply that every cell changes by $\eta(h,g)$
in absolute value. The common branch keeps every cell probability
at least $1/8$, so the one-person chi-squared divergence in either
direction is at most $32\eta(h,g)^2\le b_0^4/(2L^2)$. A single answer
has zero divergence. With a hard cap of $n$ people, condition on the
prescribed design, padding unused records with empty observations.
Section~\ref{sec:info} bounds total variation by
$\sqrt n\,b_0^2/(2L)$. To reach $1/3$ we must have
\[
 n\ge\frac{4L^2}{9b_0^4}
   =\frac{\gamma^4}{36}\frac{L^2}{\eps^4}.
\]
Together with \eqref{eq:exact} and the same-delay construction this
proves Theorem~\ref{thm:pair}.

\section{A common last visit controls the whole menu}\label{sec:propagate}

We prove \eqref{eq:main}. The difficult case is a person whose total
decline is small. Dividing by the final failure probability removes the
amplitude, and matching two actual measurements ensures that we can
put the amplitude back without leaving the allowed parameter range.

Fix $y$ and abbreviate
\[
 B=y(T),\qquad \delta=\max_{A\in\Coh}\rho_A(y),\qquad K=10000.
\]
Since $0\le y(h)\le B$ throughout the menu, the zero fit proves
\eqref{eq:main} whenever $B\le K\delta$. Otherwise write
\[
 z_h=y(h)/B,\qquad \eta=\delta/B<10^{-4}.
\]

\subsection{The normalized maps}

For $t\in\T$ the ratio $m=T/t$ is an integer at least three. Put
$S_j(q)=\sum_{i=0}^{j-1}q^i$. For $c=2,3$ define $g_{m,c}$ by
\begin{equation}\label{eq:maps}
 z=\frac{1}{S_m(q)},\qquad
 g_{m,c}(z)=\frac{S_c(q)}{S_m(q)},\qquad 0\le q\le1 .
\end{equation}
Strict increase of $S_m$ makes this a well-defined map on $[1/m,1]$.
For a fitted curve $f=f_{b,v}$ with $f(T)>0$, put $q=v^t$.
Dividing the values at $t,ct$ by $f(T)$ gives exactly the two
coordinates in \eqref{eq:maps}. Lemma~\ref{lem:two} applied at $t,T$
therefore ensures $z_t\in[1/m,1]$ for the observed curve.

\begin{lemma}\label{lem:slopes}
Both maps are nondecreasing and $g_{m,c}$ is $c$-Lipschitz. For
$g=g_{m,2}$, uniformly in $m$, one has
\begin{align}
 g'(z)&\ge 3/2 &&\text{if }z\le1/8,\label{eq:expand}\\
 g'(z)&\le 1/2 &&\text{if }z\ge4/5,\label{eq:contract}\\
 g(z)&\ge1-(1-z)^2 &&\text{throughout the domain}.\label{eq:rise}
\end{align}
\end{lemma}
\begin{proof}
Where $q>0$, the quantity $qS'_j(q)/S_j(q)$ is the mean index
under weights proportional to $q^i$, $0\le i<j$. It increases weakly
with $j$, since each new index lies above the previous ones.
Thus $S_c/S_m$ is nonincreasing in $q$. Differentiating with respect
to $z$ gives
\[
 0\le g'_{m,c}(z)=S_c(q)-S_m(q)\frac{S'_c(q)}{S'_m(q)}
       \le S_c(q)\le c .
\]
Here $S'_m(q)\ge1$, so the endpoint bounds hold by continuity.

For doubling, $g(z)=z(1+q)$ and
$g'(z)=1+q-S_m(q)/S'_m(q)$. Since $(1-q)S_m(q)=1-q^m\le1$,
we have $q\ge1-z$, which gives \eqref{eq:rise}.
If $z\le1/8$, each normalized weight $q^i/S_m(q)$ is at most
$1/8$. The smallest possible mean results from filling the first eight
indices with mass $1/8$ each. Thus $qS'_m/S_m\ge7/2$, and
$g'\ge 1+5q/7\ge3/2$ since $q\ge7/8$.
If $z\ge4/5$, then $1+q\le S_m(q)=1/z$ gives $q\le1/4$. Now
\[
 \frac{S'_m(q)}{S_m(q)}
     =\frac{1}{1-q}-\frac{m q^{m-1}}{1-q^m}
     \le\frac{1}{1-q},
\]
so $g'(z)\le 2q\le1/2$.
\end{proof}

Each scheduled triple has a fit $\widetilde f$ within $\delta$ at
its three dates. Its terminal value $\widetilde B$ is positive since
$\delta<B$. For a date $h$ on the triple,
\[
 \left|z_h-\frac{\widetilde f(h)}{\widetilde B}\right|
 \le \frac{|y(h)-\widetilde f(h)|}{B}
       +\frac{\widetilde f(h)}{\widetilde B}
        \frac{|B-\widetilde B|}{B}
 \le 2\eta .
\]
Comparing $t$ and $ct$ to this fit and using Lemma~\ref{lem:slopes}
yields
\begin{equation}\label{eq:approx}
 |z_{ct}-g_{m,c}(z_t)|\le 2(1+c)\eta,
 \qquad m=T/t,\quad c\in\{2,3\}.
\end{equation}
For the omitted triple with $3t=T$, both sides inside the absolute
value equal one. Importantly, no fitted parameter has been passed
from one triple to another.

\subsection{Choosing one fit and controlling its error}

Choose the first dyadic $t_*\in\T$ with $z_{t_*}\ge1/16$.
Such a point exists because $z_{T/3}\ge1/3$ by the domain bound.
Use Lemma~\ref{lem:two} to choose one $f$ matching $y$ at $t_*,T$.
Set $z_h^*=f(h)/B$ and $e_h=|z_h-z_h^*|$. For this one curve the
recurrences in \eqref{eq:approx} are exact. We will propagate the
equality $e_{t_*}=0$ in both directions.

\lead{Earlier dates.}
Suppose $t<t_*$ and $e_{2t}\le12\eta$. With $g=g_{T/t,2}$,
\eqref{eq:approx} implies $|g(z_t)-g(z_t^*)|\le18\eta$.
We have $z_t<1/16$. If $z_t^*>1/8$, monotonicity and
\eqref{eq:expand} up to $1/8$ give a difference at least
$(3/2)(1/8-1/16)=3/32>18\eta$. Thus both inputs are at most
$1/8$, and \eqref{eq:expand} gives $e_t\le12\eta$.
Descending induction covers every earlier dyadic date.

\lead{Later dates.}
The global Lipschitz estimate gives $e_{2t}\le 2e_t+6\eta$.
For the first six doublings from $t_*$, or as many as the menu
allows, the errors are at most $6(2^6-1)\eta=378\eta$.
If six doublings occur, iterating \eqref{eq:rise} along the fitted
curve shows that its normalized value has reached at least
$1-(15/16)^{64}>0.98$. It remains at least this large by monotonicity.
Whenever $e_t\le378\eta$, both inputs at these later steps exceed
$4/5$, since $378\eta<0.0378$. Now \eqref{eq:contract} gives
$e_{2t}\le e_t/2+6\eta\le378\eta$. This covers the dyadic dates
through $2^L$ without an error factor growing with $L$.

\lead{Tripled dates.}
For every $t\in\T$ we have $e_{3t}\le8\eta+3e_t\le1142\eta$
by \eqref{eq:approx}. Every date is now covered. Multiplying by $B$
gives a uniform error at most $1142\delta$ in this case. Together with
the initial zero-fit case this proves \eqref{eq:main}. In particular,
the proof needs no lower bound on total decline or separation of rates.

\section{A finite test on the three-visit schedule}\label{sec:test}

The deterministic inequality holds for the entire menu of one person.
In the experiment, we see only one triple for that person. The next
argument shows why separate cohorts suffice, even if different people
show departures at different scales.

\subsection{From individual discrepancy to cohort sizes}
Choose reciprocal powers of two $e,\zeta$ with
\[
 \eps/2<e\le\eps,\qquad
 \tau=\frac{e}{2K},\qquad \tau/32<\zeta\le\tau/16.
\]
For each $A\in\Coh$ define $p_A=\Prob\{\rho_A(y)\ge\tau\}$ under
the population law. Under $H_1$, since $0\le\rho\le1$,
\[
 e^2\le \E\rho^2\le e^2/4+\Prob\{\rho\ge e/2\}.
\]
By \eqref{eq:main}, each person with $\rho\ge e/2$ has at least one
triple with $\rho_A\ge\tau$. It follows that
\begin{equation}\label{eq:sum}
 \sum_{A\in\Coh}p_A\ge\Prob\{\rho\ge e/2\}\ge3e^2/4 .
\end{equation}
This step uses a union bound on one hypothetical person's curve.
It needs no independence between discrepancies on different triples.

Assign the following numbers of people per cohort, people overall
and answers per person at each of the three visits, respectively,
\begin{equation}\label{eq:charges}
 n_0=\lceil4/e^2\rceil,\qquad N=(2L-1)n_0,\qquad
 R=\zeta^{-2}\lceil\log_2(36N)\rceil .
\end{equation}
Use fresh independent participants in each cohort. Now independence
and \eqref{eq:sum} bound the probability that every person has
discrepancy less than $\tau$ on their assigned triple by
\begin{equation}\label{eq:miss}
 \prod_{A\in\Coh}(1-p_A)^{n_0}\le
 \exp\left(-n_0\sum_{A\in\Coh}p_A\right)\le\exp(-3).
\end{equation}
Thus even a population containing only a small fraction of poorly
fitted curves is covered by the same recruitment rule.

\subsection{Estimating and fitting the three probabilities}
For each person and attended date let $\widehat y(h)$ be the fraction
of failures in the $R$ responses. Conditional on all curves the
probability of any estimation error exceeding $\zeta$ is at most
\begin{equation}\label{eq:tail}
 6N\exp(-2R\zeta^2)<1/6
\end{equation}
by Hoeffding's inequality and a union bound over $3N$ visits. For
completeness, for a Bernoulli variable $Z$ of mean $p$ the log moment
generating function of $Z-p$ has value and derivative zero at zero.
Its second derivative is the variance under exponential tilting,
at most $1/4$ since the tilted variable is still a shifted Bernoulli.
The log moment generating function is therefore at most
$\lambda^2/8$. Multiplying the bounds and applying Markov's inequality
with $\lambda=\pm4\zeta$ gives the two required tails.

The following grid permits computation even though $T$ is exponential
in $L$. Use a uniform mesh of width $\zeta$ on $[0,1]$ for $b$.
For $w=1-v$ include zero and subdivide each band
\[
 [2^{-r-1},2^{-r}]\quad(0\le r<H),\qquad
 H=\left\lceil\log_2(T/\zeta)\right\rceil ,
\]
into $1/\zeta$ equal parts, including both endpoints.
Replacing $w<2^{-H}$ by zero costs at most $T2^{-H}\le\zeta$ in the
value of $1-(1-w)^h$ for $h\le T$. On each band the derivative is at
most $1/w$, because $hw(1-w)^{h-1}\le1$ is the probability of exactly
one success in $h$ independent trials. The band mesh is $\zeta$
times its left endpoint. Thus changing $w$ to a grid point costs at
most $\zeta$ on the whole menu. The change in $b$ adds at most
$\zeta$. Every fitted curve has a grid approximation within $2\zeta$.

Evaluate each grid curve at the three assigned dates to absolute error
at most $\zeta$, obtaining $\widetilde f_{b,v}$. Reject if, for any
participant on triple $A$,
\begin{equation}\label{eq:rule}
 \min_{\text{grid }(b,1-v)}
    \max_{h\in A}|\widehat y(h)-\widetilde f_{b,v}(h)|>\tau/2.
\end{equation}
On the good event of \eqref{eq:tail}, each null participant has
residual at most $\zeta+2\zeta+\zeta=4\zeta<\tau/2$.
For a participant with $\rho_A\ge\tau$, every grid candidate has
residual at least $\tau-2\zeta>\tau/2$. Consequently the false
rejection probability is below $1/6$, and the false acceptance
probability is below $1/6+\exp(-3)<1/3$ by \eqref{eq:miss}.

\subsection{Arithmetic and observation costs}
Compute $v^h$ by repeated squaring. Use a binary mesh of width at most
$\zeta/(4T)$, rounding the input and each product down. For numbers in
$[0,1]$ the absolute errors of factors add as an upper bound on the
product error. Unfolding all reused products into a multiplication tree
gives $h$ leaves and $h-1$ internal vertices. The accumulated error is
at most $(2h-1)\zeta/(4T)<\zeta/2$. Subtraction from one and dyadic
scaling by $b$ can be done exactly. This supplies the accuracy used in
\eqref{eq:rule}.

Each delay has $O(L)$ bits. The actual computation reuses squares, so
each power takes $O(L)$ multiplications with $O(L+\log(1/e))$ bits
of precision. There are $O(H/\zeta^2)$ candidates per person and
$H=O(L+\log(1/e))$. Counting the responses and comparing the resulting
rational residuals to the threshold therefore have polynomial bit cost
in $L,1/\eps$ given $e$. The counts in \eqref{eq:charges} imply
\eqref{eq:costs}, with all $3N$ visits charged even if an early
rejection would be possible. When $L=1$ there is just one cohort.
The time to wait for delay $T$ is distinct from the cost of representing
it in binary.

\section{Limits of two simpler schedules}\label{sec:limits}

We now prove the last two assertions of Theorem~\ref{thm:main}.
With many repeated answers, closeness of two marginal success
probabilities alone gives little control of a participant's full
record. We compare laws of the entire record, using a different null
population for each restriction.

\subsection{A small fraction of exceptional participants}
Fix the design seed and consider a participant's assigned record.
Let $P$ denote its law under a null population, $Q$ its law under
a contaminating population. Independently for each participant,
replace the null draw by a contaminating draw with probability $\pi$.
The new record law $P_\pi=(1-\pi)P+\pi Q$ satisfies
\begin{equation}\label{eq:contam}
 \KL(P_\pi\|P)\le\chi^2(P_\pi\|P)=\pi^2\chi^2(Q\|P).
\end{equation}
This follows by subtracting one from the likelihood ratio. The
bounds below hold for every assignment, so Section~\ref{sec:info}
allows summation and then averaging over the seed. It suffices to
make total relative entropy tend to zero while ensuring
$\E\rho^2\ge\eps^2$.

\subsection{Two dates from the menu, with arbitrary replication}
Take $L=1$, so that $D=\{1,2,3\}$. Use the fixed contaminant
$x(h)=2^{-h}/2$ for $h>0$ from Section~\ref{sec:pairs}. Let
$d_0=\rho(1-x)$. In fact $d_0\ge1/224$. Its determinant is $1/32$,
whereas a null triple has determinant zero. For two nondecreasing
failure triples in $[0,1]$ within distance $d$, the first product
in the determinant changes by at most $3d$, and the squared increment
by at most $4d$. This gives the stated bound.

For each of the three unordered pairs of distinct dates choose a
legal single-rate curve agreeing with the contaminant at that pair,
using Lemma~\ref{lem:two}. Take the same null population for every
person, the equally weighted mixture of these three curves.
Whatever one or two dates a person is assigned, at least one component
has exactly the contaminant's response law there, including all
prescribed repeats. In particular $P\ge Q/3$ as measures and
\[
 1+\chi^2(Q\|P)=\E_Q[\dd Q/\dd P]\le3 .
\]
The matching component may depend on the assignment, but the null
population was fixed independently of it.

For sufficiently small $\eps$, set $\pi=\eps^2/d_0^2$. The squared
discrepancy in the contaminated population has mean exactly $\eps^2$.
For $N\le C_1/\eps^2$ people the total divergence is at most
$2N\pi^2=O(\eps^2)$ by \eqref{eq:contam}. The conclusion follows
even with unlimited finite repetition. The proof uses the complete
list of pairs in this three-date menu. It gives no comparison for
dates outside the menu.

\subsection{Local triples under both resource bounds}
Let $L\to\infty$ and $\eps=L^{-2/3}$. Recall
$r_j=2^{-1/2^j}$, $r_{-1}=1/4$. Under the null draw a constant failure
probability $C$ uniformly on $[1/4,5/8]$ for each person, a valid
fit with $v=0$. Under the contaminating population draw $A$ uniformly
on $[1/4,3/8]$ and set
\begin{equation}\label{eq:slow}
 y_A(h)= A+\frac{1}{4L}\sum_{j=0}^{L-1}(1-r_j^h),\qquad h>0.
\end{equation}
This places mass $A$ at zero, mass $1/(4L)$ at each displayed factor,
and the remainder at one. Its values lie in $[1/4,5/8]$.

\lead{Little variation on each local triple.}
Since $r_j^2=r_{j-1}$,
\[
 0\le y_A(2h)-y_A(h)
    =\frac{r_{L-1}^{h}-r_{-1}^{h}}{4L}\le\frac{1}{4L}.
\]
Monotonicity and two doublings therefore bound the range on
$\{t,2t,3t\}$ by $1/(2L)$.

\lead{A large discrepancy across the menu.}
For $L\ge16$, $\sum_{j=0}^{L-1}(1-r_j)\le2$ by
$1-\exp(-s)\le s$ and a geometric sum. Also $r_j^T\le1/8$ for all
$j$. Consequently
\[
 y_A(T)-y_A(1)\ge \tfrac14(7/8-2/L)\ge3/16.
\]
If $f=f_{b,v}$ fits within $1/200$, then $f(1)\ge1/4-1/200>0$
and
\[
 v=\frac{f(2)-f(1)}{f(1)}
    \le\frac{1/(4L)+2/200}{1/4-1/200}<0.11.
\]
But $f(T)-f(1)=b(v-v^T)\le v$, whereas the fit would force an increase
of at least $3/16-2/200>0.11$. Thus $\rho(y_A)\ge1/200$ for every $A$.

\lead{A record comparison uniform over the scale.}
For a given participant fix any local triple containing all assigned
dates, even if only a subset is observed. Augment the record by $C$
under the null and by $C=y_A(t)$ under the contaminant. This is an
auxiliary comparison only. It is valid even when no answer is collected
at $t$. The second law of $C$ is uniform on a translated interval of
length $1/8$ contained in the null interval of length $3/8$. Its
density ratio against the null is three on that interval and zero
elsewhere, with second moment three.

Under the contaminant $C$ determines $A$. Given $C$ in the overlap,
the answers are independent under either law. A single failure
indicator has null probability $C$ and contaminating probability
$p=y_A(h)$ within $1/(2L)$ of $C$. Its conditional likelihood ratio
has null second moment
\[
 \frac{p^2}{C}+\frac{(1-p)^2}{1-C}
 =1+\frac{(p-C)^2}{C(1-C)}\le1+\frac{2}{L^2},
\]
since $C(1-C)\ge3/16$. The product involves at most $3R$ indicators,
where $R$ counts \emph{all} answers by one person at a given date.
Multiplying conditional second moments and integrating against the
squared density ratio of $C$ gives at most $3\exp(6R/L^2)$.
Forgetting $C$ takes a conditional expectation of the likelihood
ratio under the null, so Jensen's inequality gives
\begin{equation}\label{eq:second}
 1+\chi^2(Q\|P)\le3\exp(6R/L^2)
\end{equation}
also for the original record. The bound is uniform in the triple and
in the allocation of repeats to its dates.

\lead{Conclusion.}
The answer cap gives $R=O(L^{4/3}\log L)=o(L^2)$. Take
$\pi=200^2\eps^2$, which is at most one for all sufficiently large $L$.
Then $\E\rho^2\ge\pi/200^2=\eps^2$. By \eqref{eq:contam} and
\eqref{eq:second}, for $N\le C_1L/\eps^2$ the total divergence is
\[
 O(N\pi^2)=O(L\eps^2)=O(L^{-1/3})=o(1).
\]
This proves the local-triple obstruction and completes the proof of
Theorem~\ref{thm:main}.

\section{Interpretation and limits}\label{sec:limits2}

The two-answer obstruction and the two-date obstruction have different
causes. With two answers the population covariance changes by at most
$b_0^2/(8L)$ in \eqref{eq:tel}. With many repeats one might learn a
person's two probabilities nearly exactly. Even then, on the one-scale
menu the null population can allocate a fixed fraction of its mass to
each possible pair of contaminating probabilities. The local-triple
construction spreads a substantial total decline over many scales while
keeping the change on any one triple small.

\begin{center}
\begin{minipage}{\linewidth}
\small
\textbf{Comparison of prescheduled designs.}
Write $n_*=L/\eps^2$ and $r_*=\eps^{-2}\log(2L/\eps)$.
The cap $R$ applies to all answers from a person at a given delay.
\par\smallskip
\renewcommand{\arraystretch}{1.19}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Per person & Recruitment and replication & Regime\\
\midrule
One triple in $\Coh$ & $O(n_*)$ people, $R=O(r_*)$ suffice & All $L,\eps$ in \eqref{eq:test}\\
Two answers at most & $\Omega(n_*^2)$ people necessary & $\eps\le 3/10240$\\
Two menu dates at most & $O(n_*)$ people fail for any $R$ & $L=1$, $\eps\downarrow0$\\
One local triple or subset & $O(n_*)$ people and $R=O(r_*)$ fail & $\eps=L^{-2/3}$, $L\to\infty$\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

The upper bound uses the same last delay in every cohort. It leaves
open whether that particular delay is necessary, how many people
need a third visit, and whether a hybrid of two-date schedules and
local triples attains the same bounds. The obstructions concern
prescheduling on $D$. They do not decide the performance of adaptive
designs or designs with access to other delays.

The constants in the construction allow very large numbers of
parallel items. The last visit is at $3\cdot 2^{L-1}$, which can
itself preclude follow-up. Test effects, changes in the population,
and dependence among nominally equivalent items would require
additional modeling. The guarantees quantify what a stable binary
response model permits.

\section*{Proof and authorship notes}

\lead{Formal verification.}
The \href{https://github.com/joshnunley/retention-calendar/tree/v1.0.0}{Lean companion}
proves \eqref{eq:main} for the individual curves in \eqref{eq:model}.
For Section~\ref{sec:test}, it also proves that
if the best fit on the full menu has error at least $e/2$, then
on some scheduled triple every fit has error at least $e/20000$.
The statistical guarantees, computational costs and lower bounds
are proved in the paper.

\lead{Use of AI.}
Joshua Nunley directed the research. OpenAI Codex (GPT-6) contributed
extensively to developing the arguments, including the preliminary
work in Section~1.4, checking the literature, writing the paper
and preparing the Lean proofs. AI review is distinct from human review.

\end{document}